\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,booktabs,microtype,tikz}
\definecolor{ink}{HTML}{193758}
\definecolor{teal}{HTML}{006E69}
\definecolor{rust}{HTML}{AC4819}
\usepackage[colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal,pdfauthor={Da Wu},pdftitle={Extremes and Sharp Independence Thresholds in Random Contingency Tables}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}
\newcommand{\TV}{d_{\rm TV}}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\Geom}{\operatorname{Geom}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Poi}{\operatorname{Poisson}}
\newcommand{\Law}{\mathcal L}
\newcommand{\ii}{\mathrm i}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,#1}}
\title{\bfseries Extremes and Sharp Independence Thresholds in Random Contingency Tables}
\author{Da Wu}
\date{}
\begin{document}
\makeatletter
\begin{center}
{\LARGE \@title\par}\vspace{.7em}
{\large \@author\par}
\end{center}
\makeatother
\begin{abstract}
Consider a uniform nonnegative integer table with $h$ margins $R$ and $n$ margins $D$ on each side, where $R/n\to b>0$, $D=Cn+O(1)$, $C>0$, $h\to\infty$ and $h=o(n)$. If the typical mean $x$ of the exceptional corner tends to infinity, then its largest entry $M$ satisfies a Gumbel law with normalization $M\log(1+1/x)-2\log h$. At bounded means we approximate exceedance counts at extreme levels by Poisson laws with level-dependent parameters. Above the transition $b>C+\sqrt{C(1+C)}$, the joint law on a deterministic corner pattern approaches independent geometric laws of mean $x$ in total variation if and only if the sum of the squared row and column degrees of the pattern is $o(h^2)$. The extreme-value laws and the independence criterion extend to equal-margin integer squares whose cell means stay bounded away from zero. The sharp cutoffs are $o(h)$ for rows and $o(h^{2/3})$ for square side lengths. We obtain a relative-error enumeration formula above the transition.
\end{abstract}
\begingroup\small\tableofcontents\endgroup
\clearpage
\section{Introduction}\label{sec:intro}
A diagonal and a full row of an $h\times h$ square each contain $h$ entries. Suppose the table is uniform with equal margins and cell means bounded away from zero. As $h$ grows, the diagonal approaches a sample of independent geometric variables in total variation, while the distance for the row tends to one. Indeed the row total is fixed, an event of vanishing probability under the product law. What property of the observation pattern separates the two? And if we inspect all $h^2$ entries but record only the largest, can independence still predict its law? We answer both questions for a growing exceptional corner above a phase transition. The criterion for independence also applies to the classical equal-margin model.

\subsection{The Model}
Let $X$ be uniform on the nonnegative integer $(h+n)\times(h+n)$ matrices having row and column margin vectors
\[
 (\underbrace{R,\ldots,R}_{h},\underbrace{D,\ldots,D}_{n}),
 \qquad h\to\infty,\quad h=o(n),\quad D=Cn+O(1),\quad R/n\to b,
\]
where $C,b>0$ are fixed and the margins are positive integers. Write $Y=(X_{ij})_{i,j\le h}$, $a=C+\sqrt{C(1+C)}$, and $v(u)=u(1+u)$. Write $[h]=\{1,\ldots,h\}$. All logarithms are natural. Constants denoted by $K,c$ may change between occurrences and can depend on fixed scale bounds. Our geometric law on $\{0,1,\ldots\}$ has mean $u$, variance $v(u)$ and survival probabilities $q(u)^m$, where
\[
 q(u)=u/(1+u),\qquad \lambda(u)=-\log q(u).
\]
The finite typical means in the corner, sides and ordinary square are respectively $x,y,z$. They solve
\begin{equation}\label{means}
 hx+ny=R,\qquad hy+nz=D,\qquad q(x)q(z)=q(y)^2.
\end{equation}
We derive these equations and their limiting scales in Section~\ref{sec:input}. In particular, $x\to\infty$ precisely when $b\ge a$, and $x\sim (b-a)n/h$ when $b>a$. We call the latter case supercritical.

\subsection{The Largest Entry}
\begin{theorem}[Extreme Values]\label{extreme}
Write $M=\max_{i,j\le h}Y_{ij}$, $N_m=\sum_{i,j\le h}\one_{\{Y_{ij}\ge m\}}$ and $\tau_m=h^2q(x)^m$. Uniformly over positive integers $m$ with $\tau_m$ in a fixed compact subset of $(0,\infty)$,
\[
 \TV(\Law(N_m),\Poi(\tau_m))=o(1),
 \qquad \Pp(M<m)=e^{-\tau_m}+o(1).
\]
If $b\ge a$, then for each real $t$,
\begin{equation}\label{gum}
 \Pp\{\lambda(x)M-2\log h\le t\}\longrightarrow \exp(-e^{-t}).
\end{equation}
When $x\log h/\log n\to\infty$, the same limit holds for the largest entry of $X$. This condition holds for $b>a$ and throughout $R-an=O(\sqrt{nh})$.

For a uniform $h\times h$ nonnegative integer square $Y$ with all margins $hx$ integral, $h\to\infty$ and $x\ge x_*>0$, the Poisson approximation above holds as well, and \eqref{gum} holds if $x\to\infty$.
\end{theorem}
\noindent\textit{Proof idea.}
The relevant tail probability is of order $h^{-2}$. An additive bound on a marginal may far exceed that probability. Given the corner margins, subtracting $m$ from each marked cell expresses a joint tail as a ratio of counts. Lemma~\ref{shift} traps the logarithm of this ratio between two slopes taken at much larger displacements. The error in each endpoint count need only be bounded on the logarithmic scale. Section~\ref{direct} proves the equal-margin assertion by Fourier inversion.

\smallskip\noindent\textit{Consequence.}
Capping the corner at $m-1$ retains a fraction $e^{-\tau_m}+o(1)$ of all tables. At a bounded limiting mean the fractional part of the real threshold matters. For diverging means the lattice spacing disappears, but replacing the exact rate by $1/x$ can still introduce an order-one error. Section~\ref{sec:extreme} gives an example.

\subsection{A Sharp Uniform Threshold}
For a deterministic set $I\subseteq[h]^2$ of distinct cells, put
\[
 \Delta(I)=\TV(\Law(Y_I),\Geom(x)^{\otimes I}),\qquad
 \TV(P,Q)=\sup_A|P(A)-Q(A)|.
\]
A row or column has degree equal to its number of marks.
\begin{theorem}[Uniform Threshold]\label{threshold}
In all three regimes, for $1\le k\le h^2$,
\[
 \max_{|I|=k}\Delta(I)\le K\sqrt{k/h}.
\]
If $b>a$, then for any sequence $1\le k\le h^2$,
\[
 \max_{|I|=k}\Delta(I)\to0\quad\Longleftrightarrow\quad k=o(h).
\]
Still assuming $b>a$, the same equivalence holds for the first $k\le h$ cells of one row. If also $k/h\to1$ in that row, the distance tends to one.
\end{theorem}
\noindent\textit{Proof idea.}
Keep a square of about half the side length unobserved, together with two rectangles. The rectangles absorb prescribed row and column sums, and the remaining square absorbs the last margins. This bounds the entropy cost of observing the opposite square by $O(h)$ on average after discarding rare margins. Symmetry spreads this cost among the marked cells. Conversely, sampling a positive fraction of a row lowers the variance of its sum by a detectable fraction.

\smallskip\noindent\textit{Consequence.}
Theorem~\ref{threshold} removes the $\log(h+1)$ factor in the squared bound of \cite[Theorem~1.2]{W}. It allows, for example, $h/\sqrt{\log h}$ entries rounded down, regardless of their positions. A square of side $o(\sqrt h)$ is permitted. Sharpness here concerns the worst pattern of a given size.

For $I\subseteq[h]^2$ write $d_i,e_j$ for the numbers of marks on row $i$ and column $j$, respectively, and set
\[
 \mathcal E(I)=\sum_{i=1}^h d_i^2+\sum_{j=1}^h e_j^2 .
\]
\begin{theorem}[Pattern Criterion]\label{matching}
Suppose $b>a$. For every deterministic sequence of patterns $I$,
\[
 \Delta(I)\to0\quad\Longleftrightarrow\quad \mathcal E(I)=o(h^2).
\]
The same equivalence holds when $Y$ itself is a uniform $h\times h$ nonnegative integer table with all margins equal to $hx$, provided $hx$ is integral, $h\to\infty$ and $x\ge x_*>0$. In both models the density relative to the geometric product converges to one in $L^2$ when $\mathcal E(I)=o(h^2)$.
\end{theorem}
\noindent\textit{Proof idea.}
In Fourier inversion, fixing marked entries deletes one characteristic function per mark. Lemma~\ref{outer} localizes the remaining product even when $x$ grows faster than any power of $h$. Near zero the second moment of the density involves an inner product of two independent Gaussian vectors. Its variance is controlled by the squared degrees. Conversely, if the squared degrees are too large, products of pairs of entries on the same line detect the constraints.

\smallskip\noindent\textit{Consequence.}
A full matching has distance tending to zero. A square may contain many more than $h$ observations, but it eventually encounters a different obstruction. The following thresholds are exact in the sense of convergence to zero.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Pattern & $\mathcal E(I)$ & Product approximation iff\\
\midrule
$k$ cells of a row & $k^2+k$ & $k=o(h)$\\
$d$ disjoint permutation matrices & $2hd^2$ & $d=o(\sqrt h)$\\
$p\times q$ rectangle & $pq(p+q)$ & $pq(p+q)=o(h^2)$\\
$p\times p$ square & $2p^3$ & $p=o(h^{2/3})$\\
\bottomrule
\end{tabular}
\end{center}
The margin probability used in this proof also gives a relative-error enumeration formula for the growing supercritical block, equation~\eqref{count}. Its correction contains contributions from both diagonal squares.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.37cm,y=.37cm,draw=ink]
\foreach \offset in {0,13,26}{
\begin{scope}[shift={(\offset,0)}]
\draw[step=1,gray!55,thin] (0,0) grid (8,8);
\draw (0,0) rectangle (8,8);
\end{scope}}
\foreach \i in {0,...,7}{
\fill[rust] (\i+.15,7.15) rectangle (\i+.85,7.85);
\fill[teal] (13.5+\i,7.5-\i) circle (.32);}
\fill[teal!20] (26,4) rectangle (30,8);
\fill[ink!15] (30,0) rectangle (34,4);
\draw[step=1,gray!55,thin] (26,0) grid (34,8);
\draw[thick] (26,4)--(34,4) (30,0)--(30,8);
\foreach \x/\y/\letter in {28/6/J,32/6/A,28/2/B,32/2/H}
\node[fill=white,inner sep=1pt] at (\x,\y){$\letter$};
\node at (4,-1.1){$\Delta\to1$};
\node at (17,-1.1){$\Delta\to0$};
\node at (30,-1.1){\small Completion};
\end{tikzpicture}
\caption{A row and a matching, illustrated at $h=8$. The limits concern $b>a$ and $h\to\infty$. At right, after observing $J$, rectangles $A,B$ supply the top row sums and left column sums. The square $H$ is still free.}\label{fig:marks}
\end{figure}

\noindent\textit{A finite comparison.}
At $h=4$ with equal margins four, the $10\,147$ tables give a total variation distance of $221/256$ for one row and approximately $0.300$ for the diagonal. These numbers can be reproduced by filling successive rows with all weak compositions dominated by the residual column margins. For each possible sample $s$ of four entries with multiplicity $N_s$, sum $\min(N_s/10\,147,2^{-4-\sum s_i})$ over the observed samples and subtract from one. This includes the missing product mass outside the observed support.

\subsection{Related Work and Reading Guide}
Dittmer, Lyu and Pak \cite{DLP} identified the transition at $B_c=a/C$ for $b=BC$ and polynomial block sizes. Theorem~A.3 of their extended version compares a fixed vector with geometric laws. Its bound for a vector meeting the corner vanishes for $h=\lfloor n^\delta\rfloor$ with $\delta>1/2$. The growing-corner theorem in \cite{W} covers all $h\to\infty$, $h=o(n)$, including the thin and critical regimes. We give a shorter derivation of the side-sum bounds needed here, adapting the profile comparison of \cite[Section~8]{W}.

For independent geometric variables the exact logarithmic rate and the role of lattice spacing are classical, see \cite[Proposition~3.1]{CF}. The issue here is the effect of simultaneous margin constraints on events of vanishing probability. For a single fixed sum, Diaconis and Freedman \cite[Theorem~4.1]{DF} compare a uniform composition with independent geometric variables. Fixing both collections of sums creates a dependence on incidence patterns.

For equal-margin integer squares, Wu \cite[Theorem~1.2 and Remark~1.3]{U} gives a product approximation for $o(h/\log h)$ observations under the assumptions of that paper. The earlier sufficient condition on square side length is $o(\sqrt{h/\log h})$. Theorem~\ref{matching} gives the necessary and sufficient condition $o(h^{2/3})$. The earlier maximum estimate \cite[Theorem~1.5]{U} is one-sided. In the continuous doubly stochastic model Chatterjee, Diaconis and Sly \cite[Theorems~2 and~4]{CDS} obtain a maximum bound and a product approximation on small squares. The fixed-row density comparisons in \cite[Lemma~3.3]{CDS} and \cite[Proposition~3.6]{U} are relevant precedents for reserving unobserved entries. Our equal-margin results allow unbounded means in integer tables. For instance they give a full matching approximation at equal margins, including in the bounded-mean case.

The geometry of a pattern has appeared in other models. Greenhill and McKay \cite[extended version, Theorems~2.2--2.3]{GM} obtain degree corrections to probabilities of prescribed patterns in dense binary matrices. Their point probabilities and our total variation criterion address different questions. For binary tables with exceptional margins, Wu studies Bernoulli approximation for entries and row segments \cite{WuBin} and compares counts with the independence heuristic \cite{WuBinCount}. For rectangular blocks of Haar orthogonal matrices, Jiang and Ma \cite[Theorem~1]{JM} give a sharp comparison with independent normals, with sufficiency also in Stewart \cite{St}. In that comparison the product of the side lengths determines convergence to zero. For the integer tables here the sum of the two lengths enters as well.

Lyu and Mukherjee \cite[Theorem~1.27 and Remark~1.28]{LM} treat mixtures of entries with general margins. Their Conjecture~2.1 asks for a logarithmic upper bound under tameness. A diverging corner in a bounded bulk lies outside that setting. Our arguments use smoothness only after conditioning. Two inputs are especially important, the smooth enumeration estimates of Barvinok and Hartigan \cite{BH} and the discrete midpoint theorem of Leake and Mohammadi Yekta \cite{LY}.

Section~\ref{sec:input} records the inputs. Section~\ref{sec:extreme} proves Theorem~\ref{extreme}. Section~\ref{sec:entropy} proves Theorem~\ref{threshold}. Sections~\ref{sec:fourier} and~\ref{sec:criterion} prove the pattern criterion and give a second proof of the supercritical maximum law, independent of the moment and midpoint inputs.

\section{Conditioning on the Corner Margins}\label{sec:input}
\subsection{Inputs from the Two-Level Model}
The typical table maximizes $\sum_{ij}g(Z_{ij})$ subject to the given margins, where
$g(u)=(1+u)\log(1+u)-u\log u$ with $g(0)=0$. Positive margins admit a strictly positive real table by taking the product of the margins divided by their total. The infinite right derivative at zero and strict concavity give positivity and uniqueness. Thus $\log q(Z_{ij})$ is additive in the row and column parameters, by Lagrange multipliers. Symmetry gives \eqref{means}. Independent geometrics at these means assign the same mass to every feasible table.

Here are the scales needed below. Write $A(t)=t+\sqrt{v(t)}$, so that $q(A(t))^2=q(t)$ and $A(C)=a$. Since $y\le R/n$, we have $z\to C$. Also $y\le A(z)$. Along any subsequence where $x$ stays bounded, $y\to b$ and $q(x)\to q(b)^2/q(C)<1$. Along any subsequence where $x\to\infty$, $y\to a$ and $b\ge a$. Consequently $y\to\min(a,b)$, $x$ is bounded away from zero, and $x\to\infty$ precisely when $b\ge a$. For $b>a$ equation~\eqref{means} gives $x\sim(b-a)n/h$.

If $R-an=O(\sqrt{nh})$, then $A(z)-a=O(h/n)$ and
\[
 \log q(A(z))-\log q(y)=\tfrac12\lambda(x).
\]
The left side is comparable to $A(z)-y$ by the mean value theorem. Thus
$1/x\asymp A(z)-y=(h/n)x+O(\sqrt{h/n})$. Multiplication by $x$ shows that $x\sqrt{h/n}$ can tend neither to infinity nor to zero on a subsequence. This proves $x\asymp\sqrt{n/h}$.

Let the side sums and two fluctuation scales be
\[
 T_i=\sum_{j=1}^n X_{i,h+j},\qquad U_j=\sum_{i=1}^n X_{h+i,j},\qquad
 s=\sqrt{hv(x)},\qquad d=\min(s,\sqrt n).
\]
In the rest of this section $d$ denotes only a scale, without the leading variance constant used in \cite{W}. Given $T,U$, the corner is uniform with margins $r_i=R-T_i$, $c_j=R-U_j$, since replacing the corner by any other with these margins preserves feasibility. Put
\[
 \eta=\frac{\max_{i,j}(|r_i-hx|,|c_j-hx|)}{hx},\qquad
 L=\frac{\sum_i(r_i-hx)^2+\sum_j(c_j-hx)^2}{hv(x)}.
\]
The entropy and maximum arguments require moment bounds on these random margins. We include the details to avoid assuming the side-sum central limit theorem of \cite{W}.
\subsection{Smooth Squares}
We recall the argument for the lower bound in \cite[Lemma~8.1]{W}, including a determinant estimate used again in Section~\ref{sec:extreme}. For the next estimates the margins $r,c$ are deterministic. Write $Z$ for their own $h\times h$ typical table. Let $A$ send cell values to row sums and negative column sums omitting one vertex, let $a_e$ be its column for cell $e$, and put
\[
 V_Z=A\,\mathrm{diag}(v(Z_e)) A^{\mathsf T},\qquad
 \Gamma_Z=(2\pi)^{-(2h-1)/2}(\det V_Z)^{-1/2}.
\]
All choices of omitted vertex give the same determinant by an integral change of basis of determinant $\pm1$. For constant $Z_e=x$, the determinant of $AA^{\mathsf T}$ is $h^{2h-2}$ by a block determinant, giving
$\Gamma_h(x)=(2\pi v(x))^{-(2h-1)/2}h^{-(h-1)}$.

Write $N(r,c)$ for the count and $G(Z)=\sum_e g(Z_e)$. For $Z_e\asymp x$ uniformly, $x\ge x_*>0$, the estimate we use is
\begin{equation}\label{bh}
 N(r,c)e^{-G(Z)}\asymp \Gamma_Z .
\end{equation}
This is \cite[Theorem~1.3, (1.3.2) and Section~8]{BH}. The left side is the margin probability at the typical means. Their quadratic form has the factor $1/2$ and its determinant on the null vector's orthogonal complement is $(2h)2^{-(2h-1)}\det V_Z$, by the cofactor identity. The constants depend only on the smoothness bounds. The full counting theorem allows scales larger than any polynomial in $h$.

\begin{lemma}[Nearby Margins]\label{near}
For some fixed $\eta_0>0$, if $\eta\le\eta_0$, then
\[
 \max_e|Z_e/x-1|\le K\eta,\qquad
 \sum_e (Z_e-x)^2/v(x)\le K L.
\]
The probability $p_x(r,c)$ of these margins under independent $\Geom(x)$ entries satisfies
\[
 p_x(r,c)\ge \Gamma_h(x)e^{-K(1+L)}.
\]
\end{lemma}
\begin{proof}
Rows are ordered identically in each column by additivity. The extreme rows have average gap at most $2x\eta$, so in one column every entry divided by $x$ is within $3\eta$ of one. The function $w\mapsto x\log q(xw)$ has derivative $1/[w(w+1/x)]$ bounded above and below on $[1/2,2]$. The range of the transformed entries is the same in each column and is $O(\eta)$. Since each normalized column average lies within $\eta$ of one, this proves the first bound by monotonicity and the derivative bound.

For compatible changes $u_i,w_j$ with common total $s_0$, the lift
\begin{equation}\label{lift}
 H_{ij}=u_i/h+w_j/h-s_0/h^2,\qquad
 \sum H_{ij}^2=(\|u\|^2+\|w\|^2)/h-s_0^2/h^2
\end{equation}
has these margins. For deviations from $hx$ the entries of $H$ are bounded by $3x\eta$. The divergence from $\Geom(t)$ to $\Geom(x)$ is
$f_x(t)=g(x)+g'(x)(t-x)-g(t)$, with $f_x''(t)=1/v(t)$.
By optimality of $Z$ and Taylor expansion,
\[
 c_0\sum_e (Z_e-x)^2/v(x)
 \le\sum_e f_x(Z_e)\le\sum_e f_x(x+H_e)\le K L.
\]
For two arrays $Z,Z'$ with entries comparable to $x$, we also have
\begin{equation}\label{trace}
 |\log\det V_{Z'}-\log\det V_Z|
 \le \frac{K}{hx}\sum_e |Z'_e-Z_e|\le K\|Z'-Z\|_F/x .
\end{equation}
Indeed $a_e^{\mathsf T}(AA^{\mathsf T})^{-1}a_e=(2h-1)/h^2$ by symmetry and trace of the projection. Differentiate the log determinant along the segment, using $V\succeq c_0 x^2 AA^{\mathsf T}$ and $v'(t)=O(x)$ there. Taking $Z'$ constant at $x$, the error is $O(\sqrt L)$. The likelihood ratio on the fiber gives $p_x=N(r,c)e^{-G(Z)}\exp(-\sum_e f_x(Z_e))$, proving the claim by \eqref{bh}.
\end{proof}

\subsection{The Probability of a Side Profile}\label{sec:profile}
For any square size $N$ and mean $u\ge u_*$ bounded away from zero we use
\begin{equation}\label{sup}
 \sup_{r,c}p_u(r,c)\le K\Gamma_N(u)\qquad (N\text{ sufficiently large}).
\end{equation}
This is the upper bound of \cite[Lemma~8.1]{W}. It also follows within this paper by Fourier inversion from Lemmas~\ref{local} and~\ref{outer} for one square with no deletions. Indeed an arbitrary target contributes only a phase to the Fourier integral. The modulus estimates allow nonintegral $Nu$ and their proofs use no side-profile estimates.

Let $Q^\circ$ be the product law of the full table with geometric means $x,y,z$ on the respective blocks. Write $\mathcal A$ for the event of the prescribed margins, so $\Pp=Q^\circ(\cdot\mid\mathcal A)$. Take any two nonnegative integer vectors $t,u$ of length $h$ with $\sum_i t_i=\sum_j u_j$. Call such a pair compatible and put $r=R\one-t$, $c=R\one-u$. We need only that $(T,U)=(t,u)$ has positive probability under $Q^\circ$. Write $b_n(j)$ for the mass at $j$ of a sum of $n$ independent $\Geom(y)$ variables, extended by zero for negative $j$. Then
\begin{equation}\label{profile}
 Q^\circ(\mathcal A,T=t,U=u)
 =p_x(r,c)\left(\prod_i b_n(t_i)\prod_j b_n(u_j)\right)B(t,u).
\end{equation}
Here $B(t,u)$ is the probability of completing the ordinary square averaged over the side rectangles conditional on these sums. The conditional side rows and side columns are independent uniform weak compositions, because a geometric product has constant mass at a fixed sum. Given the sides, the two diagonal squares are independent under $Q^\circ$. These facts give \eqref{profile}.

Uniformly over all profiles, $B(t,u)\le K\Gamma_n(z)$ by \eqref{sup}. For compatible profiles in which every side sum differs from $ny$ by at most $d$,
\begin{equation}\label{bulk}
 B(t,u)\ge e^{-Kh}\Gamma_n(z).
\end{equation}
Indeed in each ordinary line the required margin has bias at most $hd/n$ from $nz$ and variance $O(h)$. For a composition of $m=O(n)$ into $n$ parts the first part has mean $m/n$ and second factorial moment $2m(m-1)/(n(n+1))$, by differentiating the first factor of $(1-t)^{-n}$ with a marking variable. Thus the expected sum of the $2n$ squared deviations is $O(nh+h^2d^2/n)=O(nh)$. With probability at least $1/2$ this sum is at most $Knh$. Every relative deviation is then $O(\sqrt{h/n})=o(1)$, and the two residual totals agree. Apply Lemma~\ref{near} with size $n$ and mean $z$ to get \eqref{bulk}.

We record two elementary estimates for a sum $S$ of $l$ independent $\Geom(v_0)$ variables with $v_0$ bounded below and $\sigma^2=lv(v_0)$. Uniformly for large $l$,
\begin{equation}\label{nb}
 \sup_j\Pp_{v_0}(S=j)\le K/\sigma,\qquad
 \E_{v_0}\exp(c|S-lv_0|/\sigma)\le K.
\end{equation}
For the first bound integrate $(1+4v(v_0)\sin^2(t/2))^{-l/2}$ on $[-\pi,\pi]$ with measure $dt/(2\pi)$. Apply $\sin(|t|/2)\ge |t|/\pi$ and the beta integral. For the second, the centered log moment generating function of one summand at $t$ is $-tv_0-\log(1-v_0(e^t-1))\le K v(v_0)t^2$ for $|t|\le c/\sqrt{v(v_0)}$ with $c$ small. Take $t=\pm c/\sigma$ and multiply the moment generating functions. Also $b_n(j)\ge c/\sqrt n$ for $|j-ny|\le\sqrt n$ since $y$ lies in a compact subinterval of $(0,\infty)$. Indeed Stirling's bounds in $\binom{n+j-1}{j}q(y)^j/(1+y)^n$ give a factor comparable to $n^{-1/2}\exp(-nf_y(j/n))$, with $nf_y(j/n)=O(1)$ there.

\begin{lemma}[A Common Total]\label{common}
For all large $n$,
\[
 Q^\circ(\mathcal A)\ge
 e^{-Kh}\Gamma_n(z)\,n^{-h}(d/s)^{2h-1}.
\]
\end{lemma}
\begin{proof}
Use compatible profiles in $[ny-d,ny+d]^{2h}$. The number of row vectors is at least $d^h$ for large $n$. Their sums take at most $2hd+2$ values. By Cauchy--Schwarz at least $d^{2h}/(2hd+2)$ ordered pairs of vectors have equal totals. These profiles give positive corner margins since $d/(hx)=O(h^{-1/2})$. They satisfy $L\le 2h$ and $\eta=o(1)$. In \eqref{profile} use Lemma~\ref{near}, the lower bound on $b_n$, and \eqref{bulk}. Finally
\[
 \Gamma_h(x)=(2\pi)^{-(2h-1)/2}\sqrt h\,s^{-(2h-1)} .
\]
Absorb factors polynomial in $h$ into $e^{-Kh}$. Keeping the power $2h-1$ of $d/s$ avoids a loss depending on $n$ when $h$ grows slowly.
\end{proof}

\subsection{Uniform Moment Bounds}
\begin{lemma}[Side Sums]\label{side}
For every fixed positive integer $p$,
\begin{equation}\label{moment}
 \E |T_i-ny|^p+\E |U_j-ny|^p\le K_p d^p .
\end{equation}
In particular,
\begin{equation}\label{eta}
 \E\eta^p\le K_p h^{1-p/2},\qquad \E L\le Kd^2/v(x)\le Kh.
\end{equation}
\end{lemma}
\begin{proof}
We first prove $\E|T_1-ny|\le Kd$. Put $H(t)=\sum_i |t_i-ny|/d$. We claim $\E e^{cH(T)}\le e^{Kh}$ for small fixed $c>0$.

If $d=s$, fix the corner under $Q^\circ$. The probability of satisfying all remaining constraints is at most $K^{2h+1}n^{-h}\Gamma_n(z)$ by \eqref{nb} and \eqref{sup}. By Lemma~\ref{common} the corner density under $\Pp$ relative to its product law is thus at most $e^{Kh}$. On $\mathcal A$, $T_i-ny=hx-r_i$, with $r_i$ the corner row sum. Under the product those $h$ row sums are independent, so \eqref{nb} with $l=h$ gives the claim.

If $d=\sqrt n<s$, apply \eqref{sup} on both diagonal squares in \eqref{profile}. Delete the factor $b_n(u_h)$ at cost $K/\sqrt n$, since compatibility fixes $u_h$. Sum over the other $2h-1$ coordinates, dropping restrictions, and apply \eqref{nb} to the $h$ tilted row factors. This gives
\[
 \E_{Q^\circ}[\one_{\mathcal A}e^{cH(T)}]
 \le e^{Kh}\Gamma_n(z)\Gamma_h(x)/\sqrt n .
\]
Division by Lemma~\ref{common} gives the desired bound since $n^{-h}(\sqrt n/s)^{2h-1}=n^{-1/2}s^{-(2h-1)}$. Jensen's inequality and symmetry now yield $\E|T_1-ny|\le Kd$ in both cases.

To raise the moment order, split row one into two vertices incident respectively on ordinary and exceptional columns. Specifying $T_1=j$ prescribes their sums $j,R-j$. The resulting reduced signed incidence matrix is totally unimodular (expand any minor along a column with at most one nonzero, otherwise the sum of the rows is zero). The fibers are finite and their sizes give the masses up to the same normalizer. They have interval support in $j$ by convexity for real feasibility and integrality at integer right sides. The midpoint theorem \cite[Theorem~1.4]{LY} shows that these masses are log-concave.

For clarity, both one-sided tails of a log-concave integer mass with interval support are log-concave. For masses $p_j>0$ the ratio $\sum_{l\ge0}p_{j+l}/p_j$ is nonincreasing, by the consecutive mass ratios. Thus the successive survival ratios are nonincreasing, and reflection treats the other tail. Choose integer $L_0=\lceil 4Kd\rceil+2$ with $K$ from the first-moment bound. At $\lfloor ny\rfloor-L_0$ the upper tail is at least $3/4$, and at $\lfloor ny\rfloor+L_0$ it is at most $1/4$, by Markov's inequality. Each further step of length $2L_0$ decreases it by a factor at most $1/3$, until it vanishes. Apply the same reasoning to $-T_1$. This proves \eqref{moment} by summation, with transposition for $U_j$. Equation~\eqref{eta} follows since $d\le s$ and $x$ is bounded below.
\end{proof}

For later use, the survival sequence of any one entry is log-concave by subtracting an integer from the entry and applying \cite[Theorem~1.4]{LY} to the shifted margins. For a nonnegative variable of this kind with mean at most $A$, the tail at $\lceil 2(A+1)\rceil$ is at most $1/2$ and each further step of this length costs another factor $1/2$. Outside the corner the means are bounded by $R/n$ or $D/n$ by symmetry and the row constraints. In the corner the mean is $x+O(d/h)=O(x)$ by Lemma~\ref{side}. Hence for fixed $p$,
\begin{equation}\label{cell}
 \E |Y_{ij}-x|^p\le K_p v(x)^{p/2}.
\end{equation}
\section{Rare Events in the Corner}\label{sec:extreme}
\begin{lemma}[Joint Upper Tails]\label{shift}
For deterministic margins as in Lemma~\ref{near} with $\eta\le\eta_0/2$, fix $k$ distinct marks $I$. Write $\Pp_{r,c}$ for the uniform law with these margins. Uniformly for integers $0\le m\le x\sqrt h$,
\[
 \log\Pp_{r,c}(Y_e\ge m,\ e\in I)
 =m\sum_{e\in I}\log q(Z_e)+O_k\left(\frac m{x\sqrt h}\right).
\]
\end{lemma}
\begin{proof}
Let $u_i,w_j$ count the marks on each row and column. Put $J=\lceil x\sqrt h\rceil$ and $F(l)=\log N(r-lu,c-lw)$ for integral $|l|\le J$. These margins are positive and compatible for large $h$ and their fibers are finite and nonempty (successively allocate the smaller remaining row or column total). The reduced incidence matrix $A$ is totally unimodular, by minor expansion in columns with at most one nonzero and row dependence otherwise. Theorem~1.4 of \cite{LY} applied to consecutive right sides gives discrete concavity of $F$.

At $l=\pm J$ the new margins still meet Lemma~\ref{near}. Their typical matrix $Z'$ and $Z$ have entries comparable to $x$. Use \eqref{lift} for changes $-lu,-lw$. Then $\|H\|_\infty=O_k(x/\sqrt h)$ and $\|H\|_F=O_k(x)$. The linear terms of $G$ at $Z$ on $H$ and $Z'-Z$ agree by additivity of $g'(Z_e)$. They equal $l\sum_{e\in I}\log q(Z_e)$, as is seen by using the change $-l\one_I$ in the linear term. Since $G(Z+H)\le G(Z')$ and $-g''(t)=1/v(t)$, Taylor's formula yields
\[
 c_0\|Z'-Z\|_F^2/x^2
 \le G(Z)+l\sum_{e\in I}\log q(Z_e)-G(Z')
 \le K\|H\|_F^2/x^2.
\]
Thus \eqref{trace} and \eqref{bh} give $F(\pm J)-F(0)=\pm J\sum_{e\in I}\log q(Z_e)+O_k(1)$. For $0<m\le J$ the slope from zero to $m$ lies between the slopes on $[0,J]$ and $[-J,0]$. Subtracting $m$ at each mark bijects the event with the shifted fiber, so the log probability is $F(m)-F(0)$. The case $m=0$ is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{extreme} for the two-level model]
First work along a subsequence on which $\tau_m\to\tau\in(0,\infty)$. By \eqref{eta} with $p=8$, the event $\eta\le h^{-1/4}$ has probability tending to one. On it $\log q(Z_e)=\log q(x)+O(h^{-1/4}/x)$ uniformly by Lemma~\ref{near}. The level assumption gives $m=O(x\log h)$ since $x\lambda(x)$ is bounded below. Lemma~\ref{shift} now gives a conditional joint probability $(1+o(1))q(x)^{km}$ uniformly for every fixed $k$ and all placements. The conditional falling factorial moment of order $k$ is $(1+o(1))(h^2)_k q(x)^{km}\to\tau^k$. These moments determine the Poisson limit, uniformly on the good profiles (apply the method of moments to any sequence of them). Average the conditional probabilities of each integer count, which are bounded by one. This avoids requiring control of high factorial moments on the exceptional event.

Convergence of the point masses to a probability distribution on the nonnegative integers implies convergence in total variation, by truncating at a large fixed integer. The same holds for $\Poi(\tau_m)$ tending to $\Poi(\tau)$. Every sequence of intensities in the prescribed compact set has a convergent subsequence, proving the uniform claim. Take $N_m=0$ for the maximum.

If $x\to\infty$, set $m=\lfloor(2\log h+t)/\lambda(x)\rfloor+1$. Then $h^2 q(x)^m\to e^{-t}$ because $\lambda(x)\to0$. This gives \eqref{gum}.

The uniform tail estimate following Lemma~\ref{side} and a union bound give a maximum of order $O_{\Pp}(\log n)$ outside the corner. Under the stated growth condition $M\sim 2x\log h$ in probability, so the two maxima agree with probability tending to one. For $x\gtrsim\sqrt{n/h}$ the condition follows by separating $h\le\sqrt n$ and $h>\sqrt n$.
\end{proof}

\subsection{Why the Finite Rate Matters}
Take $R=bn+O(1)$, $b>a$, and $x_0=(b-a)n/h$. Following the expansion in the proof of \cite[Corollary~6.4]{W}, now for general $h=o(n)$ tending to infinity, put
$\chi=aA'(C)+v(a)/(2(b-a))$. From \eqref{means},
$z=C-ah/n+o(h/n)$ and $\log q(A(z))-\log q(y)=\lambda(x)/2$. Since $(\log q)'=1/v$, we obtain $y=a-\chi h/n+o(h/n)$ and $x=x_0+\chi+o(1)$. Consequently
\[
 \frac{1}{x_0\lambda(x)}=1+\frac{\chi+1/2+o(1)}{x_0}.
\]
If $(h/n)\log h\to\ell<\infty$, then $M/x_0-2\log h$ converges to a standard Gumbel shifted by $(2\chi+1)\ell/(b-a)$. If $\ell=\infty$ the same statistic diverges to positive infinity in probability. In particular $h=\lfloor n/\log n\rfloor$ already gives a nonzero shift, as in Figure~\ref{fig:drift}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=3.1cm,draw=ink,font=\small]
\foreach \y in {0,0.5,1}{
 \draw[gray!30] (-2.5,\y)--(8,\y);
 \node[left] at (-2.5,\y) {$\y$};}
\draw[->] (-2.5,0)--(8.4,0) node[right] {$t$};
\draw[->] (-2.5,0)--(-2.5,1.12);
\foreach \j in {-2,0,2,4,6,8}{\draw (\j,0)--++(0,-.025) node[below] {$\j$};}
\draw[teal,very thick] plot[domain=-2.5:8,samples=130] (\x,{exp(-exp(-\x))});
\draw[rust,very thick,dashed] (-2.5,0)--(.9,0) plot[domain=.9:8,samples=130] (\x,{exp(-exp(3.694711-\x))});
\draw[<->,ink] (0,.367879)--(3.694711,.367879) node[midway,above] {$3.695$};
\node[teal,fill=white,inner sep=2pt] at (-.82,.79) {finite rate};
\node[rust] at (6.35,.66) {leading scale};
\end{tikzpicture}
\caption{Limiting distribution functions for $C=1$, $R=6n+O(1)$ and $h=\lfloor n/\log n\rfloor$. The solid curve is for $\lambda(x) M-2\log h$. The dashed curve is for $M/x_0-2\log h$. The horizontal displacement survives as $n\to\infty$.}\label{fig:drift}
\end{figure}
\section{Sampling an Arbitrary Set of Cells}\label{sec:entropy}
\subsection{A Square Left for Completion}
Write $Q$ for the product of $h^2$ copies of $\Geom(x)$. We apply \eqref{sup} and \eqref{nb} to different parts of the unobserved cells. Let $p=\lfloor h/2\rfloor$, $l=h-p$ and $J=[p]^2$. Fix the entries in $J$. Under $Q$, completing a prescribed margin pair first requires $p$ row sums and $p$ column sums in the disjoint rectangles of Figure~\ref{fig:marks}. After revealing those rectangles, apply \eqref{sup} to the remaining square. Thus
\begin{equation}\label{upper}
 Q(\text{margins }r,c\mid Y_J)\le
 (K/(x\sqrt l))^{2p}K\Gamma_l(x)\le e^{Kh}\Gamma_h(x).
\end{equation}
In the last inequality the powers of $v(x)$ cancel up to $(v(x)/x^2)^p$ and the size ratio contributes $(h/l)^{h-1}$.

\begin{proof}[Proof of the upper bound in Theorem~\ref{threshold}]
For each profile with $\eta\le\eta_0$, the density on $J$ relative to $Q_J$ is the conditional probability in \eqref{upper} divided by $p_x(r,c)$. Thus its log is bounded above by $K(h+L)$ by Lemma~\ref{near}. The event $B=\{\eta\le\eta_0\}$ has complement of probability $O(1/h)$ by \eqref{eta} with $p$ there equal to four. Write $P^B$ for the corner law given $B$. Convexity of relative entropy and \eqref{eta} yield
\[
 \KL(P^B_J\|Q_J)\le K(h+\E[L\mid B])\le K'h .
\]
For $k\le p$ we can permute rows and columns to put $I$ inside $J$. The mixed law $P^B_J$ is invariant under independent permutations of these $p$ rows and $p$ columns. In a fixed order of $J$, expand the divergence of each translate of $I$ by the chain rule. Enlarging the conditioning in each term to all preceding cells of $J$ increases its expected divergence by convexity, since the reference is a product. Averaging over permutations, each position is used with probability $k/p^2$. This proves
$\KL(P^B_I\|Q_I)\le (k/p^2)\KL(P^B_J\|Q_J)$.
Pinsker's inequality and $\Pp(B^c)=O(1/h)$ give the bound. For $k>p$ increase the constant and use $\Delta\le1$.
\end{proof}

\subsection{The Loss of Variance in a Row}
\begin{proof}[Proof of sharpness in Theorem~\ref{threshold}]
Suppose $b>a$. For $S_k=\sum_{j\le k}Y_{1j}$, exchangeability of the columns within that row gives
\[
 \Var S_k=\frac{k(h-k)}{h-1}\Var Y_{11}
 +\frac{k(k-1)}{h(h-1)}\Var T_1.
\]
Indeed $S_h=R-T_1$, which fixes the off-diagonal covariance. Here $\Var T_1=O(n)=o(hv(x))$ and $\Var Y_{11}/v(x)\to1$ by the upper bound just proved for one cell and \eqref{cell}. Indeed $Y_{11}/x$ tends to a mean-one exponential by geometric scaling, with convergence of its first two moments by the fourth-moment bound. Also $|\E Y_{11}-x|\le Kd/h$, so $|\E W_k|\le K\sqrt{k}d/(h\sqrt{v(x)})=o(1)$ for the variable below. For $k/h\to\rho\in(0,1]$ it follows that
\[
 W_k=(S_k-kx)/\sqrt{kv(x)},\qquad \E W_k^2\to1-\rho.
\]
Under the product, $W_k$ converges to a standard normal by Lyapunov's theorem, since the standardized fourth moments of geometric variables are bounded for $x\ge x_*$. If the distance vanished along a subsequence, testing against $\min(W_k^2,A)$ then letting $A\to\infty$ would force $\liminf\E W_k^2\ge1$. When $\rho=1$, $W_k\to0$ in probability under the table law. Intervals $[-\epsilon,\epsilon]$ followed by $\epsilon\downarrow0$ give distance tending to one. For arbitrary $k$ with $k/h$ not tending to zero, take a subsequence and use a pattern containing a fixed positive fraction of one row. Projection cannot increase total variation.
\end{proof}

\section{Fourier Estimates for Marked Patterns}\label{sec:fourier}
We work directly on the full table. Its two diagonal squares have different scales. Treating all means as comparable would lose uniformity for slowly growing $h$. The estimates below use one angular origin per group.

\subsection{Two Groups of Vertices}
Each class of the complete bipartite graph (rows, columns) has groups of sizes $m_1=h$, $m_2=n$. In block $ab$ set $u_{11}=x$, $u_{12}=u_{21}=y$, $u_{22}=z$ and $v_{ab}=v(u_{ab})$. Throughout Sections~\ref{sec:fourier}--\ref{sec:criterion} we assume
\begin{equation}\label{scales}
 x\asymp n/h,\qquad y,z\asymp1,\qquad h\to\infty,\quad h=o(n).
\end{equation}
We also treat a single group of size $h$ with $x\ge x_*>0$ and $hx$ integral, omitting all terms involving the second group. Write $w_a=\sqrt{v_{aa}}$ and $D_a=\sum_b m_b v_{ab}\asymp m_aw_a^2$. Thus $D_1\gtrsim n$ for two groups.

Use $A,a_e,V,\Gamma$ as in Section~\ref{sec:input} for this graph with one vertex pinned, means $u_e$, variances $v_e=v(u_e)$ and integral expected margins. Write $r$ for the dimension after pinning. For angles $\theta$ put $\theta_e=a_e^{\mathsf T}\theta$ and $\xi_e=\sqrt{v_e}\theta_e$ in real coordinates. Set
\[
 f_e(t)=\frac{e^{-\ii tu_e}}{1+u_e(1-e^{\ii t})},\qquad
 F(\theta)=\prod_e f_e(\theta_e),\qquad B=|F|.
\]
Here $f_e$ is the centered geometric characteristic function. The estimates for moduli alone also hold at nonintegral expected margins. Moduli are periodic, and $F$ is periodic by integrality of the expected margins. Torus integrals use normalized Haar measure $d\mu=d\theta/(2\pi)^r$. Thus the probability of these margins under the independent reference laws is $\int F\,d\mu$. The real integral of $\exp(-\theta^{\mathsf T}V\theta/2)$ with the same normalization is $\Gamma$.

Marks $I$ lie in the first diagonal block. In this section assume $\mathcal E(I)=o(h^2)$. Thus $k=|I|=o(h^{3/2})$ by Cauchy--Schwarz and the maximum degree $\Delta_*=o(h)$. Let $B_{-I}$ denote the product of unmarked moduli.

\subsection{Gaussian Estimates Near the Origin}
Fix one row anchor per group. Measure each vertex from its group's anchor and, for two groups, retain the angle between anchors. These differences along an auxiliary tree on the vertices are unimodular coordinates modulo common rotation. The initial pinned vertex may therefore be changed freely, even if it is later removed. Let $\mathcal C$ be the box where absolute within-group differences to anchors are at most $\epsilon/w_a$ and the relative angle has magnitude at most $\epsilon$. Take real representatives near zero there, with $\epsilon$ small and fixed.

We also use cores with at least $0.9m_a$ rows and columns in each group and the marked edges optionally deleted. For such a graph with precision $V_0$, the Gaussian with covariance $V_0^{-1}$ satisfies
\begin{equation}\label{resist}
 \Var_0(\theta_v-\theta_w)\le
 \begin{cases}
 K/(m_a w_a^2)&v,w\text{ in group }a,\\
 K/n&v,w\text{ in different groups}.
 \end{cases}
\end{equation}
Indeed two vertices on the same side in one group have at least $m_a/2$ common neighbors. Average along the length-two paths through these neighbors to bound the squared difference by $K/(m_aw_a^2)$ times the quadratic energy. For opposite sides average over neighbors of the second vertex using the same-side bound for the first segment. For different groups join through a uniformly chosen cross edge, bounding its mean square by $K/(hn)$ times the energy and using the within-group bounds at both ends. These paths imply connectivity. Taking the supremum of squared difference divided by energy gives \eqref{resist}.

\begin{lemma}[Local Integral]\label{local}
For the full graph or any such core write $H_j(S)=\sum_{e\in S}|\xi_e|^j$. Given $A_0>0$, take $\epsilon$ sufficiently small. Then
\[
 \E_0[\one_{\mathcal C}\exp\{A_0(H_4(\mathrm{all})+H_3(I))\}]\le K.
\]
Here $\mathrm{all}$ denotes all present edges and we include the cubic sum only for the intact full graph with no factors deleted. The integral of the characteristic modulus on this box is at most $K\Gamma_0$ for the corresponding graph.
\end{lemma}
\begin{proof}
For $0\le t\le A_0$ multiply the Gaussian density restricted to the box by $\exp(tH)$, where $H$ is the sum in parentheses, and normalize. Since $|\xi_e|\le K\epsilon$, the Hessian of $tH$ is bounded above by $V_0/2$ for small $\epsilon$. The density is therefore proportional to $\exp(-\theta^{\mathsf T} V_0\theta/4)$ times an even log-concave function extended by zero. Completing the square bounds the moment generating function of $l^{\mathsf T}\theta$ at $s$ by $\exp(s^2 l^{\mathsf T} V_0^{-1}l)$. Indeed the remaining convolution is even and log-concave by Pr\'ekopa's theorem \cite[Theorem~7]{Pre}, hence maximal at zero. Absolute moments of order $j$ are thus bounded by $K_j(l^{\mathsf T}V_0^{-1}l)^{j/2}$. By \eqref{resist} the variance proxies for $\xi_e$ are $K/m_a$ on diagonal squares and $K/n$ on cross edges. Hence the tilted expectation of $H$ is at most $K(1+h/n+k/h^{3/2})$ for two groups, with $h/n$ omitted for one. Integrate this logarithmic derivative from zero to $A_0$. Finally
\[
 |f_e(t)|=(1+4v_e\sin^2(t/2))^{-1/2},\qquad
 \log |f_e(\theta_e)|\le -\xi_e^2/2+K\xi_e^4
\]
on the box. Summation proves the integral bound.
\end{proof}

\subsection{Outside the Box}
\begin{lemma}[Localization after Deletion]\label{outer}
For sufficiently small fixed $\epsilon$, $\int_{\mathcal C^c}B_{-I}\,d\mu=o(\Gamma)$, including when $x$ exceeds every power of $h$. In fact the proof gives $O(e^{-ch}\Gamma)$ for some $c>0$.
\end{lemma}
\begin{proof}
Let $B_a,\Gamma_a$ denote the modulus and Gaussian integral of the complete diagonal square $a$ alone, retaining every factor.

\smallskip\noindent\textit{Crude integral bounds.}
For a square of size $m=m_a$ and variance $w^2=w_a^2$,
\begin{equation}\label{tree}
 \int B_a^{1/4}\,d\mu_a\le e^{Km}\Gamma_a .
\end{equation}
Each edge belongs to a uniform spanning tree with probability $p=(2m-1)/m^2$. By H\"older the integral is bounded by the geometric mean of tree integrals with exponent $1/(4p)$ per tree edge. Tree differences give independent Haar coordinates by removing leaves. Each scalar integral is at most $K/(w\sqrt m)$ by the beta integral used in \eqref{nb}, valid also for real exponents of order $m$. Compare with $\Gamma_m(u_{aa})$.

The retained modulus $B_{1,-I}$ is at most $B_1^{1/2}$ for large $h$. For the weight $b(t)=\tfrac12\log(1+4v(x)\sin^2(t/2))$, the weight of an angular difference is bounded by a constant times the sum along any path of length three. Use the triangle inequality for chords and $\log(1+3\sum u_i)\le3\sum\log(1+u_i)$ for $u_i\ge0$. Average over all $h^2$ choices of intermediate column and row for each deleted edge, allowing repeated vertices. Each edge receives coefficient at most $K(2\Delta_*/h+k/h^2)=o(1)$. The missing weight is therefore $o(1)$ times the full weight.

For two groups,
\begin{equation}\label{factor}
 \Gamma\ge e^{-Kh}\Gamma_1\Gamma_2/\sqrt{hn}.
\end{equation}
The relative angle has diagonal precision $2hnv_{12}$. Bound the determinant by this entry times the determinant with that angle fixed at zero. In the latter, cross edges add positive forms to the two separate pinned precisions. Their relative trace is at most $Khn(1/(hx^2)+1/n)=O(h)$ by \eqref{resist}. Use $\log(1+t)\le t$ on eigenvalues. Also, for fixed internal angles, integration of cross moduli over the relative angle costs at most $K/\sqrt{hn}$ by H\"older on the $2hn$ factors and the scalar integral estimate.

\smallskip\noindent\textit{Dispersed angles.}
Complete the one-group argument first, skipping every step involving cross edges. Then apply it to the second square in the two-group argument. Use circular distance and choose $\delta>0$ small compared with $\epsilon$ and the fixed lower bounds on $w_a$. Call a group dispersed if at least $10^{-4}m_a^2$ pairs across its two classes have distance greater than $\delta/w_a$. In this case its retained diagonal modulus is at most $e^{-c m_a^2}$ since only $o(h^2)$ edges were removed. Keep half this saving and apply \eqref{tree} to the rest. For a single group this suffices. For two groups, dispersion of group two costs $e^{-cn^2+O(n+h)}$ relative to \eqref{factor} after integrating the relative angle. For dispersion of the first group alone use $\int B_2\,d\mu_2\le K\Gamma_2$ by the one-group result without deletions and Lemma~\ref{local}. Here only moduli occur, so $nz$ need not be integral. The relative cost is then $e^{-ch^2+O(h)}$.

\smallskip\noindent\textit{Clusters and exceptional vertices.}
Without dispersion at least $0.99m_a$ rows have at least $0.99m_a$ columns within $\delta/w_a$. Use any such row as temporary anchor. All those rows lie within $2\delta/w_a$ of it since their nearby column sets intersect. Call a vertex bad if its distance to this anchor exceeds $4\delta/w_a$. At most $0.02m_a$ vertices per group are bad. In summing bounds for given anchors we can average over all choices of row anchors at constant cost, since a fixed positive fraction qualify for each configuration. Indeed, with $g$ groups and $E_\alpha$ the event that all rows in the anchor tuple $\alpha$ qualify, on the nondispersed set we have
\[
 1\le \frac{0.99^{-g}}{\prod_a m_a}\sum_\alpha\one_{E_\alpha}.
\]
Multiply by the integrand restricted to $\mathcal C^c$ before integrating. Thus we use a bound uniform in the chosen anchors without paying a factor $n$ when $h$ grows slowly.

If temporary anchors in different groups differ by more than $\epsilon/2$, at least a fixed fraction of cross edges have distance at least $\epsilon/4$ for small $\delta$. Extract $e^{-chn}$ and bound the diagonal integrals by \eqref{tree}. The ratio to \eqref{factor} tends to zero. Otherwise, when no vertex is bad, the configuration lies in $\mathcal C$ for the original anchors. Within-group distances are at most $8\delta/w_a$ and the change in relative angle is at most $4\delta(1/w_1+1/w_2)$.

For a given nonempty bad set let $l_a$ be its size in group $a$ and $l=\sum l_a$. Each bad vertex at distance $t$ has at least $m_a/2$ retained edges to good opposite vertices of its group at distance at least $t/2$ from it. These edges are disjoint for distinct bad vertices. Discard other factors incident on bad vertices. Integrating the angle of that vertex costs at most
\[
 K\int_{4\delta/w_a}^{\pi}(1+c w_a^2t^2)^{-m_a/4}\,dt
 \le \frac{K e^{-c' m_a}}{w_a\sqrt{m_a}}.
\]
Use half the exponent at the lower limit and the rest for the scalar integral. The good core lies in the box for the temporary anchors. Its integral is at most $K\Gamma_0$ by Lemma~\ref{local}.

Finally
\begin{equation}\label{core}
 \Gamma_0/\Gamma\le \exp\{K(l+k/h)\}
 \prod_a(Kw_a\sqrt{m_a})^{l_a}.
\end{equation}
Indeed use bad coordinates relative to their own anchors in the full precision. Each bad diagonal entry is $D_a$. By the block determinant inequality and Hadamard's inequality it remains to compare the good principal block with $V_0$. Setting each bad coordinate to zero contracts that vertex to its own anchor. In particular a cross edge with two bad endpoints becomes an edge between the anchors. The extra forms consist of omitted good marks and contracted edges incident on bad vertices. By \eqref{resist}, the former have relative trace $O(k/h)$, each contracted intra-group edge costs $O(1/m_a)$ and each contracted cross edge costs $O(1/n)$. Writing $V_{\rm good}$ for that principal block gives
\[
 \log\frac{\det V_{\rm good}}{\det V_0}
 \le\tr(V_0^{-1}(V_{\rm good}-V_0))
 \le K\left(\frac{k}{h}+l+\frac{l_1n+l_2h}{n}\right).
\]
Omit the last term for one group. Taking square roots, the other factors in $\Gamma_0/\Gamma$ are bounded by $(2\pi)^{l/2}\prod_a D_a^{l_a/2}$, proving \eqref{core}.

Summing gives a relative bound at most
\[
 K e^{Kk/h}\left\{\prod_a (1+K e^{-c'm_a})^{2m_a}-1\right\}=o(1)
\]
since $k/h=o(\sqrt h)$. Anchor averaging prevents a factor $n$ multiplying the contribution from a single bad vertex in the smaller group.
\end{proof}

\subsection{The Probability of All Margins}
\begin{proposition}\label{mass}
For two groups under \eqref{scales} with $z\to C>0$,
\[
 \int F\,d\mu=(1+o(1))\Gamma\exp\left(\frac23-\frac1{6v(C)}\right).
\]
For one group the exponential factor is $\exp(1/3-1/(6v(x)))$.
\end{proposition}
\begin{proof}
Write $\gamma$ for the real centered Gaussian of precision $V$. On $\mathcal C$, using the branch at zero, expand
\begin{equation}\label{expand}
 \log F=-\theta^{\mathsf T}V\theta/2-\ii P_3/6+P_4/24
 +O\left(\sum_e|\xi_e|^5\right),\qquad
 P_j=\sum_e\kappa_j(u_e)\theta_e^j ,
\end{equation}
where $\kappa_3(u)=v(u)(1+2u)$ and $\kappa_4(u)=v(u)(1+6v(u))$. The expansion follows by differentiating $\log f_e$, with a uniform remainder since $u/\sqrt{v(u)}\le1$ and the logarithm series converges uniformly for sufficiently small standardized complex arguments. By \eqref{resist} the expected sum of absolute fifth powers is $O(h^{-1/2})$ and $\gamma(\mathcal C)\to1$ by Gaussian tails.

Here is an explicit decomposition under $\gamma$. In block $ab$ the differences have the form
\[
 \theta_{ij}=L_{ai}+R_{bj}+t_{ab},\quad
 L_{ai}=(G_{ai}-\bar G_a)/\sqrt{D_a},\quad
 R_{bj}=(G'_{bj}-\bar G'_b)/\sqrt{D_b}.
\]
The four lists of standard normals are independent, and the block constants are independent of all lists. They have density proportional to $\exp(-\sum_{ab}m_am_bv_{ab}t_{ab}^2/2)$ on $t_{11}+t_{22}=t_{12}+t_{21}$. For one group use just two lists and an unconstrained $t_{11}$. Indeed these subspaces span the additive arrays, are orthogonal for the weighted energy and the displayed precisions follow by summation. The sign of the column contrast can be absorbed by symmetry.

In two groups the standardized constants $m_aw_a t_{aa}$ tend jointly to independent standard normals. To see this, start with independent standard normals $\sqrt{m_am_bv_{ab}}\,t_{ab}$ and project orthogonally to the constraint. Its normal has diagonal components $O(1/n)$ and off-diagonal components of order $1/\sqrt{hn}$. In particular every standardized constant is tight. Also $D_a/(m_aw_a^2)\to1$ for each group.

Put $\rho_a=\kappa_3(u_{aa})/w_a^3$ and $\lambda_a=\kappa_4(u_{aa})/w_a^4$. Consider subsequences along which these bounded coefficients converge. With $m=m_a$, the contribution to $P_3$ of diagonal block $a$ is
\begin{equation}\label{cubic}
 \rho_a\left(\frac1{\sqrt m}\sum_i(G_{ai}^3-3G_{ai})
 +\frac1{\sqrt m}\sum_j((G'_{aj})^3-3G'_{aj})
 +6m w_a t_{aa}\right)+o_{\Pp}(1).
\end{equation}
Indeed for any block, with $L=L_a$, $R=R_b$, $t=t_{ab}$, the sum of cubes is
\[
 m_b\sum L_i^3+m_a\sum R_j^3+
 3t(m_b\sum L_i^2+m_a\sum R_j^2)+m_am_b t^3.
\]
For a standard normal list, $\sum (G_i-\bar G)^3=\sum(G_i^3-3G_i)+O_{\Pp}(1)$ by the sample variance estimate. The sum of centered squares divided by $m$ tends to one. This gives \eqref{cubic}. For a cross block the two pure cubic terms are of orders $O_{\Pp}(n\sqrt h/D_1^{3/2})$ and $O_{\Pp}(h\sqrt n/D_2^{3/2})$, both $o_{\Pp}(1)$. The term linear in $t$ is $O_{\Pp}(\sqrt{hn}(1/D_1+1/D_2))=o_{\Pp}(1)$, and the last term is negligible.

For $P_4$ the cross blocks have expected absolute contribution $O(h/n)$ by \eqref{resist}. For a diagonal square, terms containing $t$ vanish in probability by H\"older, since $m^2(w_a t)^4=o_{\Pp}(1)$ and the fourth-power sum of standardized contrasts is tight. The two pure fourth powers and the mixed term contribute respectively $3,3,6$ before multiplication by $\lambda_a$, by the law of large numbers for the centered lists. Odd mixed terms vanish by centering. Thus $P_4=12\sum_a\lambda_a+o_{\Pp}(1)$.

The independent contrast sums in \eqref{cubic} each have limiting variance six and are asymptotically Gaussian by the ordinary central limit theorem. Hence $P_3$ tends to a centered normal of variance $\lim 48\sum_a\rho_a^2$. By Lemma~\ref{local} the integrand $F e^{\theta^{\mathsf T}V\theta/2}\one_{\mathcal C}$ is bounded in $L^2(\gamma)$. Lemma~\ref{outer}, \eqref{expand} and uniform integrability give
\[
 \frac{\int F\,d\mu}{\Gamma}
 =\exp\left(\sum_a(\lambda_a/2-2\rho_a^2/3)\right)+o(1).
\]
Since $\rho_a^2=4+1/v_{aa}$ and $\lambda_a=6+1/v_{aa}$, the assertion follows on every such subsequence.
\end{proof}

In particular, for the supercritical margins of Section~\ref{sec:intro}, the number of full tables equals
\begin{equation}\label{count}
 (1+o(1))\exp\left(h^2g(x)+2hng(y)+n^2g(z)+\frac23-\frac1{6v(C)}\right)\Gamma .
\end{equation}
This follows by division by the common mass of a feasible table. The constant in \eqref{count} comes from both diagonal squares. The full covariance determinant in $\Gamma$ retains the sides. This is a relative-error estimate, complementing the logarithmic comparisons of \cite[Theorem~2.1]{LP} and the smooth case discussed in \cite{WuNote}. The equal-margin calculation agrees with \cite{CM}.

For direct computation set $c_{ab}=m_am_bv_{ab}$. Then
\begin{equation}\label{detfull}
 \det V=D_1^{2(h-1)}D_2^{2(n-1)}
 \frac{c_{12}^2(c_{11}+c_{22})+2c_{11}c_{12}c_{22}}{h^2n^2}.
\end{equation}
Indeed the unpinned Laplacian acts by $D_a$ on the sum-zero contrasts within each class and group. On the four normalized class-group indicators its matrix is $S^{-1/2}L S^{-1/2}$, where $S=\mathrm{diag}(h,n,h,n)$ and $L$ is the Laplacian of the four-cycle with weights $c_{ab}$. Each cofactor of $L$ obtained by deleting the same row and column is the sum of the four triple products, by direct expansion. For the normalized matrix the corresponding cofactors are multiplied by $S_{ii}/\det S$. Sum them to get the product of the three nonzero eigenvalues. Multiplying by the contrast eigenvalues and dividing by $2(h+n)$ gives the pinned determinant.

\section{A Criterion for Independence}\label{sec:criterion}
\subsection{The Upper Bound}
Let $Q$ now be the independent product on the full graph, and $P$ its conditional law given the margins. Assume $\mathcal E(I)=o(h^2)$. For observed values $s=(s_e:e\in I)$ the likelihood ratio $dP_I/dQ_I$ is
\begin{equation}\label{density}
 \frac{\int F(\theta)R_s(\theta)\,d\mu}{\int F\,d\mu},\qquad
 R_s(\theta)=\prod_{e\in I}\frac{e^{\ii(s_e-u_e)\theta_e}}{f_e(\theta_e)} .
\end{equation}
This is Fourier inversion with the marked coordinates fixed. The sign convention corresponds to row angles minus column angles. We have $\E_{Q_I}R_s=1$ and $|F R_s|=B_{-I}$. By Lemma~\ref{outer} and Proposition~\ref{mass}, the region outside $\mathcal C$ contributes $o(1)$ uniformly in $s$ to the difference of \eqref{density} from one.

For independent $\theta,\phi$ under $\gamma$, use $\xi_e=\sqrt{v_e}\theta_e$ and $\xi'_e=\sqrt{v_e}\phi_e$. The second-moment kernel on the box is
\begin{align}
 K_I(\theta,\phi)&=\E_{Q_I}R_s(\theta)\overline{R_s(\phi)}
 =\prod_{e\in I}\frac{f_e(\theta_e-\phi_e)}{f_e(\theta_e)f_e(-\phi_e)},\\
 \log K_I&=\sum_{e\in I}\xi_e\xi'_e+
 O\left(\sum_{e\in I}(|\xi_e|^3+|\xi'_e|^3)\right).\label{kernel}
\end{align}
Here the log denotes the sum of the individual expansions.

The covariance $\Sigma$ of $(\xi_e:e\in I)$ is dominated in positive semidefinite order by the principal submatrix on $I$ of the orthogonal projection onto additive arrays on $[h]^2$. Indeed the variance of any linear functional is the supremum of twice that functional minus the quadratic energy. Dropping energy outside the corner and optimizing over all additive corner arrays gives exactly the claimed upper bound. The projection sends an array to row means plus column means minus the grand mean, with entries
\[
 P_{ij,kl}^{*}=(\one_{i=k}+\one_{j=l})/h-1/h^2 .
\]
By eigenvalue monotonicity,
\begin{equation}\label{sig}
 \tr(\Sigma^2)\le\sum_{e,f\in I}(P^*_{e,f})^2
 \le K\left(\mathcal E(I)/h^2+k^2/h^4\right)=o(1).
\end{equation}
The bilinear term of \eqref{kernel} has variance $\tr(\Sigma^2)$. Its exponential moment at fixed real $s$ is $\det(\mathrm{Id}-s^2\Sigma^2)^{-1/2}=1+o(1)$ by diagonalization and \eqref{sig}. The cubic bound has expectation $O(k/h^{3/2})=o(1)$ and on the box has bounded exponential moments at any required fixed coefficient by Lemma~\ref{local}, taking $\epsilon$ sufficiently small. More explicitly, let $B'$ denote the bilinear sum and $J$ the sum of absolute cubes in \eqref{kernel}. On the two boxes $|K_I|^4\le\exp(4B'+4KJ)$. Apply Cauchy--Schwarz with $s=8$ and Lemma~\ref{local} with $A_0\ge 8K$, shrinking the box after fixing the Taylor bound. This gives a bounded restricted fourth moment. Since both $B'$ and $J$ tend to zero in probability, $(K_I-1)\one_{\mathcal C\times\mathcal C}\to0$ in $L^2(\gamma\otimes\gamma)$.

The mean square under $Q_I$ of $\Gamma^{-1}\int_{\mathcal C} F(R_s-1)\,d\mu$ is the integral against $\gamma\otimes\gamma$ of
\[
 \one_{\mathcal C\times\mathcal C}
 F(\theta)\overline{F(\phi)}
 e^{(\theta^{\mathsf T}V\theta+\phi^{\mathsf T}V\phi)/2}(K_I-1).
\]
All exchanges here are over a compact box with denominators bounded away from zero for each fixed size. Cauchy--Schwarz and Lemma~\ref{local} bound this by $o(1)$. Returning to \eqref{density} proves convergence of the density to one in $L^2(Q_I)$, hence in total variation.

\subsection{The Converse}
Put $\widehat Y_{ij}=(Y_{ij}-x)/\sqrt{v(x)}$ in this subsection. We record a cancellation estimate on mixed products.
\begin{lemma}\label{moment2}
For distinct corner cells $e$ and positive integer exponents $b_e$ of total at most four, let $s$ be the number of exponents equal to one. Then
\[
 \left|\E_P\prod_e \widehat Y_e^{b_e}\right|\le K h^{-s/2},\qquad
 \E_P \widehat Y_{11}^2=1+o(1).
\]
\end{lemma}
\begin{proof}
In the numerator of Fourier inversion multiply $F$ by one factor per involved cell,
\[
 H_b(t)=\frac{\E_Q[\widehat Y_e^b e^{\ii t(Y_e-x)}]}{f_e(t)} .
\]
These factors are bounded uniformly on the entire torus. Indeed the ratio with the falling factorial $(Y_e)_j$ in place of $\widehat Y_e^b$ equals
$j!(q(x)e^{\ii t}/(1-q(x)e^{\ii t}))^j$, bounded by $j!x^j$. Expand the standardized polynomial and use $x\ge x_*$. Also $|H_1(t)|\le K\sqrt{v(x)}|t|$ and $|H_2(t)-1|\le K\sqrt{v(x)}|t|$ by differentiating these ratios. Outside the box the contribution is smaller than every inverse power of $h$ by the explicit bounds in Lemma~\ref{outer} with no deletions. On the box, use Cauchy--Schwarz with the $L^2$ bound of Lemma~\ref{local} and the Gaussian moments from \eqref{resist}. Each singleton supplies $O(h^{-1/2})$. For the last assertion use $H_2-1$ and divide by the same margin probability from Proposition~\ref{mass}.
\end{proof}

For two groups we can estimate the side sum directly. The same insertion argument on two distinct side cells, standardized using $y$, gives $O(n^{-1}+e^{-ch})$ for their centered product expectation by \eqref{resist} and Lemma~\ref{outer}. Each second moment is bounded. Consequently
\[
 \E_P\Big(\sum_j \widehat Y_{1j}\Big)^2
 =\frac{\E_P(T_1-ny)^2}{v(x)}
 \le K\frac{n+n^2e^{-ch}}{v(x)}
 =O(h^2/n+h^2e^{-ch})=o(h).
\]
The exponential remainder need not be $o(1/n)$. For one group the sum vanishes identically. Thus by column permutations and Lemma~\ref{moment2},
\begin{equation}\label{cov}
 \E_P \widehat Y_{11} \widehat Y_{12}=-(1+o(1))/h .
\end{equation}
Suppose $\mathcal E(I)/h^2$ stays bounded away from zero along a subsequence. The number of ordered pairs of distinct marks sharing a row or a column is $\mathcal E(I)-2k$. This is at least $c h^2$ after reducing $c$, since $k\le\sqrt{h\mathcal E(I)/2}$. Choose one orientation along a further subsequence, say rows, containing at least $c h^2/2$ such pairs. Keep marks one at a time until the row pair count $p$ first reaches $c h^2/2$. The overshoot is at most $2h$. Write $J_i$ for the retained columns in row $i$. Consider the observable
\[
 W=\frac1h\sum_i\sum_{\substack{j,l\in J_i\\ j\ne l}} \widehat Y_{ij}\widehat Y_{il}.
\]
By \eqref{cov}, $\E_P W\to-c/2$, whereas $\E_Q W=0$. Both second moments are bounded. Indeed for two ordered pairs with zero, one or two cells in common the expectations of the products are respectively $O(h^{-2}),O(h^{-1}),O(1)$ by Lemma~\ref{moment2} or independence. The numbers of possibilities are at most $p^2$, $4hp$ and $2p$. Thus $\E W^2=O(1)$ under either law. Truncate $W$ at $\pm A$ and let $A\to\infty$. Total variation convergence would force equality of the limiting expectations. This contradiction proves necessity and completes Theorem~\ref{matching}.

Figure~\ref{fig:rect} shows why area alone cannot decide the rectangle question. For example, exponents $(3/5,3/5)$ and $(9/10,3/10)$ give the same order of area, yet only the first rectangle admits a product approximation. Indeed, the two terms in $pq(p+q)/h^2$ have orders $h^{2\alpha+\beta-2}$ and $h^{\alpha+2\beta-2}$. At the first point both decay as $h^{-1/5}$. At the second point the larger grows as $h^{1/10}$.
\clearpage

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=5cm,y=4cm,font=\small]
\fill[teal!10] (0,0)--(1,0)--(2/3,2/3)--(0,1)--cycle;
\draw[gray!50] (0,1)--(1,1)--(1,0);
\draw[ink,->] (0,0)--(1.1,0) node[right] {$\alpha$};
\draw[ink,->] (0,0)--(0,1.1) node[above] {$\beta$};
\draw[rust,very thick,dashed] (0,1)--(2/3,2/3)--(1,0);
\draw[ink!50,dotted] (0.2,1)--(1,.2);
\node[below left] at (0,0) {$0$};
\node[left] at (0,1) {$1$};
\node[below] at (1,0) {$1$};
\node[align=center,teal] at (.34,.33) {$\Delta(I)\to 0$};
\fill[teal] (.6,.6) circle (2pt) node[left] {$A$};
\draw[fill=rust,draw=rust] (.9,.3) ++(-2pt,-2pt) rectangle ++(4pt,4pt);
\node[right] at (.91,.3) {$B$};
\draw[ink] (2/3,2/3)--(.8,.88) node[right] {$(\frac23,\frac23)$};
\node[anchor=west] at (1.34,.73) {$A=(3/5,3/5)$};
\node[anchor=west] at (1.34,.52) {$B=(9/10,3/10)$};
\node[anchor=west] at (1.34,.27) {Dotted line\ \ $\alpha+\beta=6/5$};
\end{tikzpicture}
\caption{Theorem~\ref{matching} for rectangles of sides $\lfloor h^\alpha\rfloor,\lfloor h^\beta\rfloor$. The shaded region satisfies $2\alpha+\beta<2$ and $\alpha+2\beta<2$. The dashed boundary is excluded for these exact powers. Dividing both lengths by $\log h$ before rounding changes the conclusion at each boundary point with positive exponents.}\label{fig:rect}
\end{figure}

\subsection{Maxima in the Supercritical and Equal-Margin Models}\label{direct}
For the regimes of Section~\ref{sec:fourier} a direct Fourier calculation removes the dependence of the extreme-value argument on side-sum estimates and on the midpoint inequality. For fixed $I$ of size $k$ and integer $m\ge0$, memorylessness gives
\[
 P(Y_e\ge m,\ e\in I)
 = q(x)^{km}\frac{\int F(\theta)\exp(\ii m\sum_{e\in I}\theta_e)\,d\mu}
 {\int F\,d\mu}.
\]
Indeed subtracting $m$ reduces the target margins by $m\sum_{e\in I}a_e$. On $\mathcal C$ the phase changes the numerator from the denominator by at most $K_k\Gamma m/(x\sqrt h)$ using $|e^{\ii u}-1|\le |u|$, \eqref{resist} and Lemma~\ref{local}. The outer integral is $o(\Gamma)$ by Lemma~\ref{outer}. For $m=O(x\log h)$ the ratio tends to one uniformly in the positions. For $\tau_m$ in a compact subset of $(0,\infty)$, summing over ordered distinct marks gives $(1+o(1))\tau_m^k$ for each fixed factorial moment of $N_m$. The subsequence and rounding arguments in Section~\ref{sec:extreme} give the Poisson conclusion of Theorem~\ref{extreme} and the Gumbel law whenever $x\to\infty$. This proves the equal-margin assertion. For one mark in any block the absolute integral bound also gives $P(X_e\ge m)\le Kq(u_e)^m$ for every $m$. This proves the required upper bound outside the corner.

\subsection*{Further Questions}
At the critical center the corner and the two side rectangles compete even in the Gaussian approximation for an exceptional line. Does the degree criterion of Theorem~\ref{matching} persist throughout the critical window? A second problem is to determine the limiting distance at the boundary. For instance, squares of side $\lfloor t h^{2/3}\rfloor$ and a row segment of length $\lfloor s h\rfloor$ can have matching limits for $\mathcal E(I)/h^2$. Their distributions of marked degrees are very different.

\medskip\noindent\textbf{Use of AI tools.}
OpenAI's Codex was used to develop and check the mathematical arguments, search the literature, draft the text, and prepare the illustrations and verification code.

\end{document}